\documentclass[11pt]{article}
\usepackage[margin=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Thermal-polaron bias crossover in exact single-oscillator mean-force response},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\title{Thermal-polaron bias crossover in exact single-oscillator mean-force response}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\quad \texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a spin coupled to an untruncated harmonic oscillator, we calculate the exact transverse linear response of the reduced Gibbs state. Its coefficient and the thermally averaged polaron factor have opposite strict temperature dependences, and agree at exactly one inverse temperature for each nonzero coupling. We prove an explicit strong-coupling expansion of this crossover, controlled by an imaginary-time endpoint layer. The comparison is for equilibrium infinitesimal transverse fields; it does not establish finite-field accuracy or engine performance.
\end{abstract}

\section{The question}
Mean-force Gibbs states of strongly coupled quantum systems generally differ from the Gibbs states of their bare Hamiltonians. Their weak and ultrastrong limits are established in \cite{cresser}, and effective Hamiltonian methods based on reaction coordinates and polarons are developed explicitly as approximations in \cite{anto}. Exact harmonic-bath ordered-history methods are studied in \cite{roy}. Here we do not claim novelty for mean-force response methods or the distinction between an approximation and an exact Gibbs state. Our question is the precise sign crossover in one untruncated oscillator and the sharp strong-coupling scale.

Fix $\omega,\beta>0$, real $\lambda$, and consider
\begin{equation}\label{H}
 H_\Omega=\omega N+\lambda\sigma_z(a+a^\dagger)+\frac\Omega2\sigma_x,
 \qquad N=a^\dagger a,
\end{equation}
on $\mathbb C^2\otimes\mathcal F$, with the full oscillator Fock space $\mathcal F$. Write $\alpha=\lambda/\omega$, $B=\beta\omega$, $n=4\alpha^2$. We use the true spin Gibbs expectation obtained from the joint trace, and define the coefficient
\[
 A(\alpha,B)=\lim_{\Omega\to0}\frac{-2\langle\sigma_x\rangle_{\beta,\Omega}}{\beta\Omega}.
\]
The thermally averaged displacement prescription instead uses
\[
 \kappa(\alpha,B)=\exp[-2\alpha^2\coth(B/2)].
\]
We compare these two coefficients in precisely the pure transverse small-field regime. There is no residual bath in \eqref{H} and no oscillator truncation.

\begin{theorem}\label{thm}
Let $\alpha\ne0$ and put
\[
 L_B(s)=\frac{(1-e^{-sB})(1-e^{-(1-s)B})}{1-e^{-B}},\qquad 0\le s\le1.
\]
Then the full Gibbs coefficient is
\begin{equation}\label{A}
 A(\alpha,B)=\int_0^1e^{-n L_B(s)}\,ds.
\end{equation}
There exists precisely one $B_c(\alpha)>0$ such that $A=\kappa$; $A>\kappa$ for $B<B_c$ and $A<\kappa$ for $B>B_c$. Moreover, as $|\alpha|\to\infty$,
\begin{equation}\label{bc}
 B_c=\frac{2e^{n/2}}{n}\left(1+\frac1n+\frac2{n^2}+O(n^{-3})\right).
\end{equation}
When $\alpha=0$, both coefficients are identically one.
\end{theorem}

\section{Untruncated Gibbs differential}
Use the real unitary displacement $D(d)=e^{d(a^\dagger-a)}$. At $\Omega=0$ the two spin sectors are
\[
 H_\pm=D(\mp\alpha)\omega ND(\pm\alpha)-\omega\alpha^2.
\]
They are self-adjoint, lower bounded, and their heat operators are trace class at every positive temperature. The field perturbation $V=\sigma_x/2$ is bounded. In the Dyson heat expansion each order-$m$ integrand of $e^{-\beta(H_0+\Omega V)}$ has trace norm bounded by $Z_0\|V\|^m$: for heat intervals $t_j>0$ summing to $\beta$, apply Schatten H\"older with exponents $\beta/t_j$, and use operator norm for zero intervals. The simplex integration contributes $\beta^m/m!$. The series therefore converges in trace norm, justifying analyticity of the partition function and each bounded spin observable near $\Omega=0$.

Conjugating by $\sigma_z$ changes the signs of $\Omega$ and $\sigma_x$. The partition function is even, whereas the transverse spin expectation is odd. Duhamel differentiation gives
\begin{equation}\label{duhamel}
 \langle\sigma_x\rangle_{\beta,\Omega}=-\frac{\beta\Omega}{2}
 \int_0^1 C_B(s)\,ds+O(\Omega^3),
 \quad
 C_B(s)=\frac{\operatorname{Tr}\big(e^{-(1-s)\beta H_0}\sigma_xe^{-s\beta H_0}\sigma_x\big)}{Z_0}.
\end{equation}
The remainder here is for fixed $\alpha,\beta,\omega$. We do not interchange the small-field limit and a diverging inverse temperature.

The combined spin flip and oscillator parity $\sigma_x\otimes(-1)^N$ commutes with $H_\Omega$. Therefore the reduced spin matrix commutes with $\sigma_x$. Its nonscalar Hamiltonian of mean force is $h(\Omega)\sigma_x/2$ where $\langle\sigma_x\rangle=-\tanh(\beta h(\Omega)/2)$, up to an irrelevant scalar identity term. Equation \eqref{duhamel} thus gives $h(\Omega)=\Omega A+O(\Omega^3)$, so the response comparison pertains to the actual HMF, not a transformed observable in an approximate state.

\section{Exact oscillator trace}
Spin flip exchanges the two displaced oscillator sectors. The normalized contributions are identical by parity and reduce to
\[
 C_B(s)=\frac{\operatorname{Tr}(q^ND(d)p^ND(-d))}{\operatorname{Tr}((qp)^N)},
 \qquad q=e^{-(1-s)B},\quad p=e^{-sB},\quad d=2\alpha.
\]
We evaluate the genuine trace in coordinates to avoid unbounded imaginary-time Weyl factors. For $0<s<1$, both oscillator heat kernels are Hilbert--Schmidt, and in the dimensionless position coordinate the Mehler kernel is
\[
 M_q(x,y)=\frac{\exp[-((1+q^2)(x^2+y^2)-4qxy)/(2(1-q^2))]}
 {\sqrt{\pi(1-q^2)}}.
\]
This follows from the generating function of normalized harmonic oscillator eigenfunctions (the Mehler identity). The displacement translates position by $\ell=\sqrt2d$, so the Hilbert--Schmidt product trace identity gives
\[
 \operatorname{Tr}(q^ND(d)p^ND(-d))=\int_{\mathbb R^2}M_q(x,y)M_p(y-\ell,x-\ell)\,dx\,dy.
\]
Both sides are absolutely convergent by Hilbert--Schmidt Cauchy--Schwarz. Set $u=(x+y)/\sqrt2$, $v=(x-y)/\sqrt2$ and $a_q=(1-q)/(1+q)$, $a_p=(1-p)/(1+p)$. The combined Gaussian exponent is
\[
 -\tfrac12\big[a_qu^2+a_p(u-\sqrt2\ell)^2+
         (a_q^{-1}+a_p^{-1})v^2\big].
\]
Completing the square and dividing by the integral with $d=0$ gives
\[
 C_B(s)=\exp\left[-\frac{2d^2a_qa_p}{a_q+a_p}\right]
        =\exp\left[-d^2\frac{(1-q)(1-p)}{1-qp}\right].
\]
The unshifted trace is $(1-qp)^{-1}$ and endpoint traces equal one through direct unitary cancellation. This proves \eqref{A}. As an exact normalization check, for $q=1/2,p=1/3,d=2$, the unnormalized trace is $(6/5)e^{-8/5}$.

\section{Unique crossing and explicit mismatch}
For $0<s<1$,
\[
 L_B(s)=\frac2{\coth(sB/2)+\coth((1-s)B/2)}.
\]
Each denominator term decreases strictly in $B$ and hence $L_B$ increases strictly from zero to one. For $n>0$, dominated convergence yields $A$ strictly decreasing from $1$ to $e^{-n}$. Meanwhile $\kappa=e^{-n\coth(B/2)/2}$ strictly increases from $0$ to $e^{-n/2}$. The continuous difference is strictly decreasing and changes sign once. If $\alpha=0$, both coefficients equal one.

A completely finite parameter check follows from the maximum of $L_B(s)$: by AM--GM, $e^{-sB}+e^{-(1-s)B}$ is minimal at $s=1/2$, and $L_B(1/2)=\tanh(B/4)$. At $\alpha=B=1$ this is less than $1/4$. Thus
\[
 A(1,1)>e^{-1}>e^{-2}>\kappa(1,1),
\]
an explicit discrepancy without a finite-dimensional numerical approximation.

\section{Strong-coupling scale with two correction coefficients}
By symmetry in $s$,
\[
 A=\frac2B\int_0^{B/2}e^{-n L_B(u/B)}\,du.
\]
Uniformly on this half interval, $L_B(u/B)=1-e^{-u}+O(e^{-B/2})$ for large $B$, directly from the quotient in Theorem~\ref{thm}. Thus on any fixed positive multiplicative window of $B=2e^{n/2}/n$, the approximation of the integrand by $e^{-n(1-e^{-u})}$ has a uniform relative error $O(ne^{-B/2})$.

Separate the constant plateau and the endpoint correction
\[
 I_n=\int_0^\infty\big(e^{-n(1-e^{-u})}-e^{-n}\big)\,du
     =\int_0^1\frac{e^{-nw}-e^{-n}}{1-w}\,dw .
\]
The second expression follows by $w=1-e^{-u}$. For $0\le w\le1/2$, expand $1/(1-w)=1+w+w^2+R(w)$ with $0\le R(w)\le2w^3$. Expanding only the denominator, and evaluating exponential moments on $[0,\infty)$, gives the first three terms $1/n,1/n^2,2/n^3$ with remainder $O(n^{-4})$; the interval extension tails and the contribution of the subtracted constant on $[0,1/2]$ are exponentially small. The other half interval is also harmless: the mean-value theorem gives $0\le (e^{-nw}-e^{-n})/(1-w)\le ne^{-n/2}$ for $1/2\le w<1$. Consequently
\begin{equation}\label{In}
 I_n=n^{-1}+n^{-2}+2n^{-3}+O(n^{-4}).
\end{equation}
For $u\ge1$, the nonnegative difference $e^{-n(1-e^{-u})}-e^{-n}$ is at most $ne^{-u}e^{-n(1-e^{-1})}$. Extending the endpoint integral from $B/2$ to infinity thus contributes at most $ne^{-B/2}e^{-n(1-e^{-1})}$; on the window this is negligible even relative to every algebraic order of $I_n$. It follows uniformly on that window that
\[
 A=\left(e^{-n}+\frac{2I_n}{B}\right)
   \left(1+O(ne^{-B/2})+O(n^2e^{-B/2}e^{-n(1-e^{-1})})\right).
\]
Both displayed relative errors decay faster than $e^{-cn}$ for each fixed $c>0$. On the same window $\kappa=e^{-n/2}(1+O(ne^{-B}))$.

In particular, for fixed $t>0$ at $B=t,2e^{n/2}/n$, $A/\kappa\to1/t$. The strict monotone crossing is therefore within any two windows defined by $t<1<t'$ for all sufficiently large $n$. At the crossing the uniform exponential-error bounds give
\[
 B_c=\frac{2I_n}{e^{-n/2}-e^{-n}}(1+o(n^{-M}))
\]
for every fixed $M>0$; indeed the relative errors in the equality for $A,\kappa$ are superexponentially small while $e^{-n/2}-e^{-n}\asymp e^{-n/2}$. Substituting \eqref{In} and absorbing the exponentially small denominator correction proves \eqref{bc}. This completes the theorem.

\section{Scope}
The exact mean-force response has an endpoint layer whose mass competes with the thermal polaron factor at a scale exponential in $\alpha^2$. The result concerns a single equilibrium oscillator and the derivative with respect to the transverse field at zero. It cannot determine the error of a finite-field approximation along the diverging $B_c$, or the reduced dynamics of a residual bath. In particular it gives no direct statement about finite-time quantum heat engines, acceleration, efficiencies, inner friction, control costs, or experimental operation.

\paragraph{AI assistance and reproducibility.} ChatGPT extensively assisted mathematical research, analysis, checking and manuscript preparation under the author's direction. The proofs are analytical; standalone checks supplement rather than replace them.

\end{document}